\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,fancyhdr}
\usepackage[left=25mm,right=25mm,top=28mm,bottom=25mm,headheight=22pt,headsep=16pt,footskip=28pt]{geometry}
\definecolor{Ink}{HTML}{162E44}
\definecolor{Sea}{HTML}{06645D}
\definecolor{Note}{HTML}{42576C}
\definecolor{Line}{HTML}{A3B8C2}
\usepackage[colorlinks=true,linkcolor=Sea,citecolor=Sea,urlcolor=Sea,
  pdftitle={The shuffle equation on primitive Pythagorean triples},
  pdfauthor={Ziheng Wang},pdfsubject={Miyazaki's shuffle conjecture via spectral heights}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{Line}\leaders\hrule height .45pt\hfill}}
\newcommand{\sect}[2]{\par\addvspace{10pt}\noindent{\sffamily\large\bfseries\color{Sea}#1\quad\color{Ink}#2}\par\nobreak\vspace{2pt}\noindent\ignorespaces}
\newcommand{\tagline}[1]{\par\addvspace{5pt}\noindent{\color{Ink}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ord}{\nu}
\newcommand{\headrow}[1]{\textsf{\small\bfseries\color{Ink}#1}}
\newcommand{\Lean}[1]{\texttt{\small #1}}

\begin{document}
\vspace*{3pt}\noindent{\LARGE\bfseries\color{Ink}The shuffle equation on primitive\\[3pt]Pythagorean triples}\par
\vspace{4pt}
\noindent{\sffamily\color{Sea}Ziheng Wang}\par
\vspace{7pt}
\noindent\textbf{Abstract.}
Miyazaki asked when the hypotenuse can occur on the left of a power equation for a primitive right triangle. Using the Beal theorem of OpenAI and the dihedral height estimates of Tian, Hu and Lian, we obtain precisely the family $c=b+1$ with exponents $(1,1,2)$. Both choices of the leg on the left are covered. A congruence modulo the square of the remaining side handles the exceptional pair of exponents $(7,5)$. The low-exponent gap theorem holds independently of both inputs. Lean verifies the integral estimate and the classification conditional on a single spectral input, using the formal proof of the Beal theorem.
\sect{1}{Statement and elementary reductions}
Let $a,b,c$ be positive integers with $a^2+b^2=c^2$ and $\gcd(a,b)=1$. The sides are pairwise coprime, each exceeds one, and $c$ is odd. All exponents in this note are positive integers.

\tagline{Theorem 1 (classification using \cite{B,THL})}
With the notation above,
\begin{equation}\label{main}
 c^x+b^y=a^z \quad\Longleftrightarrow\quad c=b+1,\quad (x,y,z)=(1,1,2).
\end{equation}
For even $b$ this is Miyazaki's Conjecture 1.2 \cite{M}. For odd $b$ it excludes every solution. Interchanging the legs gives the other shuffle. The same argument gives $a^x+b^y=c^z$ only for $(2,2,2)$ in the primitive case. The ordinary equation, including nonprimitive triples, is the subject of \cite{THL,PM}.

\tagline{The surviving family}
For every odd $a\ge3$, the triple
\[
   (a,b,c)=\left(a,\frac{a^2-1}{2},\frac{a^2+1}{2}\right)
\]
is primitive and satisfies $c+b=a^2$. These are precisely the triples with $c=b+1$. For example, $13+12=5^2$. Miyazaki proved his conjecture when $c\equiv1\bmod b$ \cite[Theorem 1.3]{M}. The remaining task is to preclude the other triples and orientations.

\tagline{Fact B \cite{B}}
There is no equality $u^i+v^j=w^k$ with $u,v,w>0$, $\gcd(u,v)=1$ and $i,j,k\ge3$. This follows from the common-prime statement in \cite{B}.

\tagline{Reduction of \eqref{main}}
We have $z\ge2$. If $z=2$, then $x=1$. If also $y\ge2$, then $b^2\mid c(c-1)$, so $b^2\mid c-1$, yet $b^2=(c-a)(c+a)>c$. Thus $y=1$, and $a^2=(c-b)(c+b)$ gives both directions of the claimed characterization in this case.

Suppose $z\ge3$. If $x,y\le2$, then $(1,1)$ is impossible since $c+b\le a^2$. For $(1,2)$, $(2,1)$ and $(2,2)$, reduction modulo $a^2$ and coprimality give, respectively, $a^2\mid c+1$, $a^2\mid b+1$ and $a^2\mid2$. Each is impossible since $a^2\ge2c-1$. Fact \textbf{B} excludes $x,y\ge3$.

Order the two bases with exponents at least three as $S<L$, and write $W$ for the third side. The two large powers would satisfy
\begin{equation}\label{gap}
 |S^m-L^n|=W^e,\qquad m,n\ge3,\quad e\in\{1,2\},\qquad
 S^2+W^2=L^2\ \text{or}\ S^2+L^2=W^2.
\end{equation}
Here $L\ge4$, $W^2<2L^2$ and $S^2\ge 2L-1$. Since $L^3-S^3>W^2$ and $(S^2)^n\ge(L+1)^n>L^n+2L^2$, necessarily $n<m<2n$.
\newpage
\sect{2}{A height bound for a primitive difference}
Let $X,Y,D$ be pairwise coprime positive integers with $D=|X-Y|$. Put $M=\max(X,Y)$, $T=\min(X,Y)$ and $P=\{p\text{ prime}:p\mid XYD\}$. Require $125D\le M$ and $2,3\in P$. Define $\tau=19/41$ and set $r=.2331$ if $2^{17}D\le M$, and $r=.2405$ otherwise. All logarithms are natural and all terminating decimals denote exact rationals.

\tagline{Lemma D (proved in Section 6)}
For every choice of admissible real gains $(g_p)_{p\in P}$ as defined below,
\begin{equation}\label{D}
 \sum_{p\in P} g_p\log p
 < \tfrac16\log M+r+.1527\log(T/M)+\tfrac14\log3-.371.
\end{equation}

\tagline{Admissibility}
Write $v$ for the valuation at $p$ of the unique divisible term. For $p\mid D$ the gain must satisfy
\[
 \begin{array}{ll}
 g_p\le 1/41,\quad v\ge2 & (p=2),\\[2pt]
 g_p\le-\tau\big(\pos{1-v/3}+\tfrac12{\bf1}_{p=3}\big)&(p\text{ odd}),
 \end{array}
 \qquad [t]_+=\max(0,t).
\]
For $p\mid X$ use short tests, for $p\mid Y$ long tests. The following table gives two budgets and one additive correction $(\ell,d,\delta)$. At $p=3$ these two columns require $v\ge3$.
\begin{center}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
\headrow{Prime} &\headrow{Short column, \(p\mid X\)}&\headrow{Long column, \(p\mid Y\)}\\
\midrule
$p>3$ & $(v/2,v/2-1,0)$ & $(v/2,v/2-1,0)$ \\
$p=2$ & $(1+v/2,v/2-1,0)$ & $(1+v/2,v/2-1,0)$ \\
$p=3$ & $((v-3)/2,(v-5)/2,1/2)$ & $((v-1)/2,(v-3)/2,0)$ \\
\bottomrule
\end{tabular}\end{center}
\noindent A nonnegative real combination of tests of that column is permitted when its total first and second entries do not exceed $\ell$ and $d$, respectively. The gain may be any number at most the combined credit plus $\delta$, counted once. The entries used in this note are
\begin{center}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccll@{}}
\toprule
\headrow{Test}&$\ell$&$d$&\headrow{Weight}&\headrow{Credit}&\headrow{Source}\\
\midrule
$U_6$&$3$&$2$&$1.52$&$.84090$&\cite[Eq.~(5.2)]{THL}\\
$U_9$&$4.5$&$3.5$&$2.35$&$1.3743$&\cite[Eq.~(5.2)]{THL}\\
$U_{10}$&$5$&$4$&$2.61$&$J_{10}$&Section 3 below\\
$V_6$&$3$&$2$&$1.00$&$.34854$&$(V_5+V_7)/2$ in \cite{THL}\\
$V_7$&$3.5$&$2.5$&$1.21$&$.4235$&\cite[Eq.~(5.2)]{THL}\\
\bottomrule
\end{tabular}\end{center}
\noindent Here $U$ denotes short and $V$ long. A negative budget may preclude any admissible choice.

\tagline{Why the larger short test matters}
At the minimum even valuation $v=18$, scaling $U_9$ to the first budget $10$ gives credit about $3.055$. The proof below needs $18(.1527)+.3424=3.091$. Two copies of $U_{10}$ fit both budgets exactly and give more than $3.091$. This accounts for the only test outside the list in \cite{THL}.
\newpage
\sect{3}{Excluding the large exponents}
Set $h=11/4$, $H=19/5$, $R=287/209$, $w=2.61$ and $s_0=(\log 2)/2-(\log 3)/4$. The short test at $(5,4,w)$ in \cite[Eq.~(5.1)]{THL} gives
\[
 RJ_{10}=\int_1^h\min(wt,4,10-wt)\,\frac{dt}{t^2}
       +\int_h^H\min(wt/2,5-wt/2)\,\frac{dt}{t^2}-s_0 w.
\]
The first integrand switches at $4/w,6/w$, and the second uses $5-wt/2$. Hence we define the credit in Section 2 by the closed form
\begin{equation}\label{u10}
 J_{10}=\frac1R\left(2w-5\left(\frac1h+\frac1H\right)
 +\frac w4\log\frac{3(24/w^2)^4}{4(hH)^2}\right)>1.5455.
\end{equation}
The argument of the logarithm exceeds $1.0142^4$ by rational arithmetic. Apply $\log t\ge 1-1/t$ at $t=1.0142$ to get the stated bound.

\tagline{Proposition 2}
Under \textbf{D}, \eqref{gap} forces $n\le10$. If $L\ge2^{14}$, it forces $n\le6$ or $(n,m)=(7,8)$.

\tagline{Proof}
It suffices to consider $n\ge7$ and $m\ge9$. Put $X=S^m$, $Y=L^n$, $D=W^e$. Since $D<2L^2$ and $L\ge4$, we have $125D\le M$. Exactly one leg is even and is divisible by four. Exactly one leg is divisible by three. These statements follow by reducing the triangle identity modulo $4,8$ and $3$ and using primitivity. Write
\[
 (B_2,E_3)=\begin{cases}(.3424,19/82)& 3\mid W,\\
                         (.121,.075)& 3\nmid W.\end{cases}
\]
We claim that the following gains are admissible, with $\ord_p$ denoting the usual order,
\[
 g_p=.1527\,\ord_p(X)+.0605\,\ord_p(Y)-.309\,\ord_p(W)
       +{\bf1}_{p=2}B_2-{\bf1}_{p=3}E_3 .
\]
For $p\mid XY$, take the indicated multiple or sum, using the order $v$ of the divisible term.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
\headrow{Prime}&\headrow{\(p\mid X\), \(v\ge9\)}&\headrow{\(p\mid Y\), \(v\ge7\)}\\
\midrule
$p>3$ & $(v/9)U_9$ & $(v/7)V_7$\\
$p=3$ & $U_6+((v-9)/9)U_9$ & $V_6+((v-7)/7)V_7$\\
$p=2$ & $((v+2)/10)U_{10}$, $v\ge18$ & $((v+2)/7)V_7$, $v\ge14$\\
\bottomrule
\end{tabular}\end{center}
\noindent At $3$ the losses after correction are at most $.0334$ and $.07496$. At $2$ the short test saves at least $.15455(v+2)-.1527v\ge .3424$. The long test saves $.121$, sufficient since $2\mid L$ forces $W$ to be the hypotenuse and hence $3\nmid W$. Both second budgets hold at the indicated lower limits and improve thereafter. At odd $p\mid D$, use $2\tau/3<.309$ and the extra loss $\tau/2$ at $3$. At $2\mid D$ use $\ord_2(W)\ge2$.

Summing and applying \eqref{D}, we get
\begin{equation}\label{bound}
 .04653\,n\log L < .309\log W+C,\qquad
 C=r+\tfrac14\log3-.371-B_2\log2+E_3\log3 .
\end{equation}
Indeed $.1527\log X+.0605\log Y\ge .2132\log M+.1527\log(T/M)$, and $.2132-1/6>.04653$. We have $C<.162$, improved to $C<.155$ when $2^{17}D\le M$.
\newpage
\noindent As $\log W<\log L+.35$ and $\log L>1.38$, \eqref{bound} excludes $n\ge11$. For $L\ge2^{14}$ we have $2^{17}D\le M$ and $\log L>9.7$. The same argument excludes $n\ge8$. For $n=7$, $S^9\le 2L^7$ gives $6S<L$ since $2\cdot6^9<L^2$. Thus $W^2\le37L^2/36$ and $\log W\le\log L+1/72$. Now \eqref{bound} is impossible since
\[
 (7\cdot .04653-.309)\cdot9.7>.155+.309/72 .
\]
This proves Proposition 2. \hfill$\square$

\sect{4}{The elementary gap argument}
\textbf{Theorem 3 (unconditional).} For the sides of a primitive right triangle ordered as in \eqref{gap}, the equality there is impossible whenever
\[
 (L<2^{14}\ \text{and}\ n\le10),\qquad n\le6,\qquad
 \text{or}\qquad n=7\ \text{and}\ m\le8 .
\]
\tagline{Proof}
In the first range the hypotenuse is less than $24000$. Euclid's parametrization gives legs $a_0=f^2-g^2$, $b_0=2fg$ and hypotenuse $c_0=f^2+g^2$ with $1\le g<f\le154$. For reproducibility we use the slightly larger rectangular row bound $f\le156$. The exact finite check is specified in Section 5.

Suppose $L\ge2^{14}$. Then $m\le11$ by $n<m<2n$ and the hypotheses. Since $W^e<2L^2$,
\begin{equation}\label{size}
 \tfrac12 L^n\le S^m\le1.1 L^n,\qquad 3S<L,\quad .9L<W,\quad .9W<L.
\end{equation}
The second inequality uses $S^{n+1}\le 2L^n$ and $2\cdot3^8<L$. The last two follow by squaring. Put $q=|L-W|$, so $S^2=q(L+W)$. In fact $q>1$. Otherwise $S^2\le2L+1\le2.1 L$ and \eqref{size} yields $L\le L^{2n-m}\le 4\cdot 2.1^{11}<2^{14}$.

\tagline{A small residue}
Set $i=m\bmod 2$, $r_0=m-n-i$, $k=i+2r_0$. Modulo $W$ one has $S^2\equiv\pm L^2$, $S^m\equiv L^n$ and $L\equiv\pm q$. Cancelling the unit $L^n$ gives $U=S^i q^{r_0}\equiv\pm1\bmod W$. We have $U>1$. For each $n$ the following entries give $(k,m(r_0+1)-nk)$ in order of increasing $m$, starting at $m=n+1$.
\[
\begin{array}{c|ccccc}
 n & n+1 & n+2 & n+3 & n+4 & n+5\\ \hline
 3 & (2,2)&(3,1)\\
 4 & (1,1)&(4,2)&(5,1)\\
 5 & (2,2)&(3,-1)&(6,2)&(7,1)\\
 6 & (1,1)&(4,0)&(5,-3)&(8,2)&(9,1)\\
 7 & (2,2)
\end{array}
\]
Except at $(n,m)=(5,7),(6,8),(6,9)$, we have $k\le9$ and $nk<m(r_0+1)$. Since $UL^{r_0}\le S^k$,
\[
 (2U)^m L^{mr_0}\le 2^m\,1.1^k L^{nk}<L^{m(r_0+1)} .
\]
Here $2^{11}1.1^9<2^{14}$. Hence $U+1<W$, a contradiction. For $(6,8)$ and $(6,9)$ the positive gap between distinct squares or cubes is at least $L^3$ or $L^4$, respectively, greater than $W^2$.

\tagline{The pair \((5,7)\)}
In $\Z/W^2\Z$ put $S^2=\eta L^2$ with $\eta=\pm1$, and write $p=\eta SL$, $u=L^5$, $w=S^7-L^5=\pm W^e$. Then $u$ is a unit, $pu=u+w$, $p^3=Su$ and $w^2=0$. Multiplying the first identity by $w$ gives $pw=w$. Hence $Suw=p^3w=w$ and $p=1+Sw$. It follows that one of $SL$, $Sq$, $S(L+W)$ is $\pm1$ modulo $W^2$. Each is greater than one, and \eqref{size} gives $S(L+W)<(10/27)(19/9)W^2<W^2-1$. This contradiction proves the theorem. \hfill$\square$
\newpage
\sect{5}{Finite certificate and scope of verification}
For every $1\le g<f\le156$ take the three orderings
\[
 (a_0,c_0,b_0),\qquad (b_0,c_0,a_0),\qquad
 (\min(a_0,b_0),\max(a_0,b_0),c_0).
\]
The following loop returns true for all $12090$ pairs. Allowing both signs of the gap makes these three orderings exhaustive. No coprimality or parity filter is needed.
\begin{quote}\small\ttfamily
for each ordering (S,L,W) do\\
\hspace*{1.5em}for n from 3 through 10 do\\
\hspace*{3em}for m from n+1 through 2n-1 do\\
\hspace*{4.5em}gap = abs(S\^{}m - L\^{}n)\\
\hspace*{4.5em}check gap != W and gap != W*W
\end{quote}
\noindent The rows are verified by \Lean{decide +kernel} in \Lean{Shuffle.FiniteCore}. The parametrization and coverage argument are in \Lean{Shuffle.Params} and \Lean{Shuffle.Finite}. Combined with Proposition 2, Theorem 3 excludes every instance of \eqref{gap} under \textbf{D}. Section 1 now proves Theorem 1.

\tagline{The ordinary orientation}
If $a^x+b^y=c^z$, then $z\ne1$ since $a+b>c$. For $z=2$, $x=1$ would force $y\ge2$ and $b^2\mid a(a-1)$, whence $b^2\mid a-1$ although $b^2>c$. The symmetric case is identical. Monotonicity gives $x=y=2$. For $z\ge3$, cases with two low exponents on the left are too small. All other cases follow from \textbf{B} or the gap argument.

\tagline{Scope of the proof}
The classification uses two results from recent preprints. The common-prime theorem in \cite{B} applies immediately because the two bases on the left are coprime. The second application requires more care. Section 6 derives Lemma D from the local estimates and the global inequality of \cite{THL}, without invoking its conclusion for the ordinary orientation.

\tagline{Independent part}
The small-residue and finite arguments of Theorem 3 are independent of both preprints. The formal statement for the unrestricted range of bases at low exponents is \Lean{Shuffle.Frame.gap\_low}.
\newpage
\sect{6}{From the dihedral estimate to Lemma D}
We spell out the application of \cite[Proposition 4.3 and Lemmas 5.2--5.3]{THL}. Write $\alpha=D/M$. If $X>Y$, take $(A,B,C)=(D,X,-Y)$, and otherwise take $(D,-X,Y)$. Thus $A=B+C$, the terms are pairwise coprime, and $0<A\le T=M-D$. Crucially, $|B|=X$ always receives the short flag. Interchanging the sign of the difference never interchanges the two tests.

\tagline{One weight at each prime}
Put $s_j=\tfrac12\log2+(2j-1)\tfrac14\log3$, $j=0,1$. With $R,h,H$ as in Section 3 define
\[
 R J_j(l,d,w)=\int_1^h\min(wx,d,2l-wx)\frac{dx}{x^2}
 +\int_h^H\min(wx/2,l-wx/2)\frac{dx}{x^2}-s_jw.
\]
For $p\mid B$ or $p\mid C$ use $j=0$ or $1$ respectively. At each of the six marks of \cite[(4.4)]{THL}, and at each place over $p$, select the flag supplied by Lemma 5.2 with the same real weight $w_p\ge0$. The flag itself may depend on the mark and place. By Lemma 5.3, the gain including the valuation correction is at least $J_j(l,d,w_p)+\delta$ for the corresponding row on page 2. At $3\mid B$, the actual second entry is $\max(-1/2,(v-5)/2)$, at least the one used here. The excluded valuations $1,2$ at $3\mid BC$ cannot occur for admissible data.

For $p\mid A$ use weight zero. The first integral then contributes $-\tau[-d]_+$ after normalization since $(1-1/h)/R=19/41$. The second contributes zero. The two odd rows of Lemma 5.2 give precisely the stated odd-prime loss. For $p=2$ the correction is $1/3$ and $d$ is either $0$ or $-2/3$, giving at least $1/41$. The row $v=1$ is excluded. Take weight zero at all remaining primes, where the gain is zero.

\tagline{Combining the estimates}
The minimum of linear forms is superadditive and positively homogeneous. Each $J_j$ has these properties jointly in $(l,d,w)$ and is nondecreasing in $l,d$. Choose the combination witnessing admissibility at each prime and use the sum of the weighted third entries as $w_p$. This uses one flag per place and charges $\delta$ once. The four lower bounds before \cite[(5.2)]{THL} and Section 3 give the table on page 2. In particular $(.27352+.42363)/2>.34854$. Thus the local bounds survive the average over marks and the normalized sum over places, since $\sum_{v\mid p}n_v=1$.

Proposition 4.3 now bounds $\sum g_p\log p$ strictly by
\[
 \tfrac16\log M+\tfrac12\log Z+\tfrac14\log3-.371,\qquad
 Z^3=4-2\alpha+3\alpha^{2/3}Z,\quad Z>0.
\]
Equation (4.6) at $b=.1527$ gives $\tfrac12\log Z<r+.1527\log(1-\alpha)$. Since $1-\alpha=T/M$, this proves Lemma D. \hfill$\square$
\newpage
\sect{7}{Verification and external results}
The proof above uses the statements of the cited preprints as mathematical results. In particular, the dihedral comparison is invoked only for one weight at each prime. Its specialization to the present problem does not require a uniform choice of a flag across conjugate marks.

\tagline{Exact checks in Lean 4.34.1}
The formalization uses the namespace \Lean{Shuffle.THL}. The proposition \Lean{SingleSlot} records the preceding single-weight consequence of \cite{THL} with its exact cubic. The theorem \Lean{from\_slots} derives \Lean{Shuffle.DihedralInput} from it. The following details are checked inside that implication.
\begin{itemize}
\item \Lean{integrate10} and \Lean{exact\_fourth} evaluate both integrals for $U_{10}$ by partition and antidifferentiation. The four original test values are bounded independently by \Lean{eval\_u6}, \Lean{eval\_u9}, \Lean{eval\_v5} and \Lean{eval\_v7}.
\item \Lean{laws} verifies the combination rules. \Lean{specialize\_slot} selects nonnegative weights supported on the finite set of relevant primes.
\item \Lean{from\_cubic} derives the two archimedean estimates, using rational comparisons and a logarithm remainder bound. Thus (4.6) is also checked independently for the required coefficient.
\end{itemize}
\tagline{Remaining boundary}
The construction of the marks and the local and global spectral estimates in \cite{THL} are used on paper. The Lean result retains \Lean{SingleSlot} as an explicit hypothesis. In particular, checking the formal implication does not independently certify Proposition 4.3. The exact distinction matters because the one-band spectral theorem used internally by the Beal project has a different statement.

\tagline{Provenance}
OpenAI Codex developed the arguments, wrote the verification code and drafted the text. This research draft awaits independent review.

\end{document}